\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={One polynomial for families of biquadratic fields},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries One polynomial for families of biquadratic fields}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct common Diophantine definitions across
families of real and imaginary biquadratic fields.
A twist calculation and a finite ternary count give four
families in which the same elliptic curve retains positive
rank without an increase on a decidable set of relative
density one.
An earlier transfer then defines rational tuples with four
witnesses and, under its representation hypotheses, gives
eight witnesses for a computably enumerable set.
For two classes we also treat arbitrary prescribed finite
lists using a positive-density input.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
gave the representation theorem over the integers.
Sun~\cite{SunQuad} studied representations over quadratic
integer rings. We use the representation of Sun and Xie~\cite{SX}
only through the finite localisation step in~\cite{Full56}.
The independent rationality definition uses stability of
positive elliptic rank. Zywina~\cite{Zywina78} constructs
curves with rank one over both fields of a quadratic extension.
To keep one curve over several biquadratic extensions, we use
the density theorem of Burungale and Tian~\cite{BT79}
and, for a separate assertion, Smith's preprint~\cite{Smith79}.

For a nonzero rational number \(a\), let \([a]\) denote the
unique positive squarefree representative of the square class
of \(|a|\) over \(\Q\). Write
\[
 c(a)=2^\epsilon b,\qquad [a]=2^\epsilon b_0,\quad
 b_0\text{ odd},\quad b\in\{1,3,5,7\},\quad b\equiv b_0\bmod8.
\]
These are codes for the dyadic square classes of the absolute
values. Multiplication of codes means multiplication of odd parts
modulo eight and addition of the exponents of two modulo two.
We use the following four rows.
\[
\begin{array}{c|c|c|c|c}
 n&\text{codes of three radicands}&
 \text{codes after twisting by }n &(a,c(b))&P_n\\ \hline
 5 &(5,2,10)&(1,10,2)&(5,2)&(-4,6)\\
 7 &(5,6,14)&(3,10,2)&(14,5)&(25,120)\\
 6 &(3,2,6)&(2,3,1)&(6,3)&(12,36)\\
 14&(3,10,14)&(10,3,1)&(14,3)&(18,48)
\end{array}
\]
Here a biquadratic field has three quadratic subfields.
The codes in the second column come from their signed
squarefree radicands, taken in the indicated order. The
codes in the third column are in \(\{1,3,2,10\}\),
precisely the positive squarefree classes one, two or
three modulo eight. The fourth column specifies particular
families with two generators.

Fix any finite set \(S\) of rational primes. By the two
conclusions of Theorem~431.1 of~\cite{Full56} for a family we
mean that a single polynomial per arity defines simultaneous
rationality with four witnesses, and that one polynomial per
computably enumerable set represents it with eight witnesses,
over all unital subrings of \(\mathcal O_K[S^{-1}]\) for all
fields \(K\) in the family. Positive integer inputs have
ordinary integer witnesses. Only the second conclusion needs
Theorem~315.3 of~\cite{Full56}.

\begin{restated}{th:fields79}
The following assertions hold.
\begin{enumerate}
\item In each row of~\eqref{eq:table79} fix \(a\) and the code
of \(b\) from the fourth column. For a decidable subset of
relative density one of the positive squarefree \(b\) with
that code, the two conclusions hold simultaneously for
\[
      \Q(\sqrt{\epsilon_1 a},\sqrt{\epsilon_2 b}),
                  \qquad \epsilon_1,\epsilon_2\in\{1,-1\}.
\]
The polynomials are effective and independent of \(b\) and
the signs.
\item Using the positive-density result of
\cite[Theorem~1.5]{Smith79}, fix either the first or the
second row. For any prescribed finite list of biquadratic
fields with the three codes of that row, the two conclusions
hold for the whole list, effectively given the radicands.
Here there is no exceptional subset within that row.
\end{enumerate}
\end{restated}

Take \(a=5,b=2\). Removing squares from
\(5\cdot5,5\cdot2,5\cdot10\) gives \(1,10,2\).
The counts defined below are \(2,4,2\), all nonzero.
Figure~\ref{fig:biq79} displays the three subfields
whose twists must have rank zero.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=1.7em,row sep=1em]
 &{\Q(\sqrt5,\sqrt2)}&\\
 {\Q(\sqrt5)}\arrow[ur]&{\Q(\sqrt{10})}\arrow[u]&
 {\Q(\sqrt2)}\arrow[ul]\\
 &\Q\arrow[ul]\arrow[u]\arrow[ur]&
\end{tikzcd}
\caption{The three characters for the first field in the
first row. Arrows denote inclusions.}\label{fig:biq79}
\end{figure}
\section[Simultaneous transfer to biquadratic fields]{A common elliptic curve for lists of biquadratic fields}
\label{sec:fields79}

Rank stability in a quadratic extension with a chosen base field
does not by itself give an elliptic curve over \(\Q\)
with stable rank through two quadratic steps. We use quadratic twists of one curve over
\(\Q\). All three nontrivial characters of a biquadratic field
must then give twists of rank zero. We give two ways to meet
these three conditions. One fixes the curve and varies a field
in a family of relative density one. The other starts with a
finite list of fields and constructs one curve for that list.

For a nonzero rational number \(a\), let \([a]\) denote the
unique positive squarefree representative of the square class
of \(|a|\) over \(\Q\). Write
\[
 c(a)=2^\epsilon b,\qquad [a]=2^\epsilon b_0,\quad
 b_0\text{ odd},\quad b\in\{1,3,5,7\},\quad b\equiv b_0\bmod8.
\]
These are codes for the dyadic square classes of the absolute
values. Multiplication of codes means multiplication of odd parts
modulo eight and addition of the exponents of two modulo two.
We use the following four rows.
\begin{equation}\label{eq:table79}
\begin{array}{c|c|c|c|c}
 n&\text{codes of three radicands}&
 \text{codes after twisting by }n &(a,c(b))&P_n\\ \hline
 5 &(5,2,10)&(1,10,2)&(5,2)&(-4,6)\\
 7 &(5,6,14)&(3,10,2)&(14,5)&(25,120)\\
 6 &(3,2,6)&(2,3,1)&(6,3)&(12,36)\\
 14&(3,10,14)&(10,3,1)&(14,3)&(18,48)
\end{array}
\end{equation}
Here a biquadratic field has three quadratic subfields.
The codes in the second column come from their signed
squarefree radicands, taken in the indicated order. The
codes in the third column are in \(\{1,3,2,10\}\),
precisely the positive squarefree classes one, two or
three modulo eight. The fourth column specifies particular
families with two generators.

Fix any finite set \(S\) of rational primes. By the two
conclusions of Theorem~431.1 of~\cite{Full56} for a family we
mean that a single polynomial per arity defines simultaneous
rationality with four witnesses, and that one polynomial per
computably enumerable set represents it with eight witnesses,
over all unital subrings of \(\mathcal O_K[S^{-1}]\) for all
fields \(K\) in the family. Positive integer inputs have
ordinary integer witnesses. Only the second conclusion needs
Theorem~315.3 of~\cite{Full56}.

\begin{theorem}\label{th:fields79}
The following assertions hold.
\begin{enumerate}
\item In each row of~\eqref{eq:table79} fix \(a\) and the code
of \(b\) from the fourth column. For a decidable subset of
relative density one of the positive squarefree \(b\) with
that code, the two conclusions hold simultaneously for
\[
      \Q(\sqrt{\epsilon_1 a},\sqrt{\epsilon_2 b}),
                  \qquad \epsilon_1,\epsilon_2\in\{1,-1\}.
\]
The polynomials are effective and independent of \(b\) and
the signs.
\item Using the positive-density result of
\cite[Theorem~1.5]{Smith79}, fix either the first or the
second row. For any prescribed finite list of biquadratic
fields with the three codes of that row, the two conclusions
hold for the whole list, effectively given the radicands.
Here there is no exceptional subset within that row.
\end{enumerate}
\end{theorem}

The signs allow both totally real and totally imaginary
fields. There is no assumption on splitting at the primes
of \(S\). Simultaneity concerns the separate fields, not
their compositum.

\subsection{A finite rank-zero test}

For a positive squarefree \(u\) put \(\delta=\gcd(u,2)\) and
\[
  E_u:\quad y^2=x^3-u^2x,\qquad
  J(u)=\sum_{\substack{x,y,z\in\Z\\
             2\delta x^2+y^2+8z^2=u/\delta}}(-1)^z .
\]
We use two facts from the congruent number problem.
Tunnell's necessary condition gives
\[
                J(u)\ne0\quad\Longrightarrow\quad
                \operatorname{rank} E_u(\Q)=0 .
\]
Indeed the two counts with \(z\) even and odd must agree for
a congruent number. The curve has positive rank exactly for a
congruent number. For the conventions and the necessary
direction see~\cite[Section~1]{BT79}. Theorem~1.2 there gives
\begin{equation}\label{eq:zero79}
 \#\{u\le X:u\text{ positive squarefree},\
      u\equiv1,2,3\bmod8,\ J(u)=0\}=o(X).
\end{equation}
Only nonvanishing is used. A vanishing count is never
interpreted as a certificate of positive rank.

For any fixed nonzero squarefree integer \(d\), the map
\(b\mapsto[bd]\) on positive squarefree integers is an
involution and \([bd]\le |d|b\). Thus if \(b\) runs in
a code for which \(c(bd)\in\{1,3,2,10\}\), then
\(J([bd])=0\) excludes only \(o(X)\) of the \(b\le X\).
No independence of the different tests is needed. Each
single code contains \(\gg X\) such \(b\) up to \(X\)
before exclusions. Indeed the odd part ranges over one
odd class modulo eight. Inclusion and exclusion of odd
square divisors gives a positive main term with density
\(\frac18\prod_{p>2}(1-p^{-2})\) for the odd part,
and an error \(O(\sqrt X)\).

\subsection{Twisting and transfer}

If \(K=\Q(\sqrt A,\sqrt B)\) is biquadratic, then
\begin{equation}\label{eq:rank79}
 \operatorname{rank} E_n(K)
  =\sum_{d\in\{1,A,B,AB\}}\operatorname{rank} E_{[nd]}(\Q)
\end{equation}
for positive squarefree \(n\). Indeed on tensoring the group
with \(\Q\), the four rational character projections sum
to the identity. For the character of \(d\), points
transforming by that character are the images of rational
points on the quadratic twist. The unnormalised twist has
equation \(y^2=x^3-n^2d^2 x\), with map to \(E_n\)
given by \((x,y)\mapsto(x/d,y/(d\sqrt d))\).
Clearing a multiple removes any torsion discrepancies in
the character equations. Removing squares from \(|nd|\)
is a rational change of coordinates. This proves
\eqref{eq:rank79} also for negative radicands.

\begin{proof}[Proof of Theorem~\ref{th:fields79}]
For the first assertion take \(n\) from the first column,
and retain exactly those \(b\) satisfying
\[
                    J([nb])J([nab])\ne0.
\]
Both tests are finite, and the preceding density argument
applies with \(d=n\) and \(d=[na]\). The third required
test is constant since \([na]=1\) except in the second
row where \([na]=2\), and \(J(1)=J(2)=2\).
All fields have degree four by the distinct nonidentity
codes of their subfields. Each point \(P_n\) in the table
has infinite order. Indeed the abscissa of its double is
\[
                   \frac{(x(P_n)^2+n^2)^2}{4y(P_n)^2},
\]
nonintegral in all four cases, so Nagell--Lutz applies.
By~\eqref{eq:rank79} the rational rank is positive and
unchanged in each field and hence in every subfield.
Use the bounded-degree transfer of Section~431 of~\cite{Full56}
with degree bound four. Its polynomials depend on the
curve, \(S\) and the degree bound, and so are common
to the entire indicated family.

For the second assertion vary \(n\) among the positive
squarefree integers congruent modulo eight to the first
entry of the selected row. For each of the finitely many
signed squarefree radicands \(d\) on the list, the third
column shows that \(J([nd])=0\) removes only \(o(X)\)
possibilities up to \(X\). By the first or third assertion
of Smith's preprint~\cite[Theorem~1.5]{Smith79}, respectively,
a positive proportion of the \(n\) in this class are
congruent numbers. Thus infinitely many \(n\) of positive
rational rank survive every test. One can find such an
\(n\) by enumerating positive squarefree integers and
rational right triangles of area \(n\) in parallel and
requiring all the finite nonvanishing tests. The search
uses no effective estimate for the density errors.
Equation~\eqref{eq:rank79} and the same transfer now
give the two conclusions.
\end{proof}

For example \(n=5\) works for
\(\Q(\sqrt5,\sqrt2)\) and all its sign choices, since
the three twist indices are \(1,10,2\), with respective
counts \(2,4,2\). At \(n=5,\ a=5,\ b=34\) the test
fails because \(J(34)=0\). This illustrates why a
fixed curve and a curve selected for a finite list are
different assertions.

\subsection{The exact scope of the dyadic test}

For this particular rule, requiring all nontrivial twists
to have one of the four codes \(1,3,2,10\) while the original
has one of \(5,7,6,14\) forces the degree of a multiquadratic
field to be at most four. Indeed the code homomorphism on
the group of square classes defining the field has trivial
kernel. Otherwise a nontrivial twist would keep the original
code. Its image has at most five elements, including the
identity, so has order at most four. In degree four the
table is exhaustive. A subgroup of order four has three
distinct nonidentity elements with product one. For each
initial code, multiplying it into the four permitted target
codes and retaining triples of product one gives just the
second column. This argument concerns only this sufficient
residue rule. It says nothing against rank stability in
higher degree. Nor does the density bound for \(n\equiv6\bmod8\)
alone give a positive proportion separately in each of
the codes \(6,14\). We have not used it in that way.

The script \path{checks/check_fields79.py} enumerates the
dyadic triples, checks the four points and the signed
ternary counts, and tests the involution and the field
certificates on finite ranges.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{Full56} T. Zhu.
\emph{Fixed and varying denominators in Diophantine equations}.
Accompanying research manuscript, version 79, December 2026.
\bibitem{DPR} M. Davis, H. Putnam and J. Robinson.
\href{https://doi.org/10.2307/1970289}{The decision problem for exponential Diophantine equations}.
\emph{Ann. of Math.} (2) \textbf{74} (1961), 425--436.
\bibitem{Mat} Yu. V. Matiyasevich.
\href{https://doi.org/10.1070/IM1971v005n01ABEH001004}{Diophantine representation of enumerable predicates}.
\emph{Math. USSR-Izv.} \textbf{5} (1971), 1--28.
\bibitem{SX} Z.-W. Sun and J. Xie.
\href{https://hexagonmath.org/pdf/2612.00568v1}{On Hilbert's tenth problem with 4 or 5 unknowns}.
Hexagon preprint 2612.00568v1, 6 December 2026.
\bibitem{SunQuad} Z.-W. Sun.
\href{https://arxiv.org/abs/2608.03992}{On Diophantine equations over the integer rings of quadratic fields}.
Preprint, arXiv:2608.03992, 2026.
\bibitem{Zywina78} D. Zywina.
\href{https://arxiv.org/abs/2505.16960}{Rank one elliptic curves and rank stability}.
arXiv:2505.16960 (2025), Theorems 1.2 and 1.5.
\bibitem{BT79} A. Burungale and Y. Tian.
\href{https://doi.org/10.1016/j.jnt.2021.05.001}{The even parity Goldfeld conjecture: Congruent number elliptic curves}.
J. Number Theory (2022), Theorem 1.2.
\bibitem{Smith79} A. Smith.
\href{https://arxiv.org/abs/1603.08479v2}{The congruent numbers have positive natural density}.
Preprint, arXiv:1603.08479v2, Theorem 1.5.
\end{thebibliography}
\endgroup
\end{document}